\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp occupation tails for the superdiffusive elephant random walk},
  pdfauthor={Yiheng Fang}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathcal F}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\sgn}{sgn}
\title{Sharp occupation tails for the superdiffusive\\ elephant random walk}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The superdiffusive elephant random walk visits each site only finitely often
almost surely, yet the expected number of visits is infinite. We determine
the upper tail of the total occupation of any nonempty finite set \(F\).
For drift \(aS_n/n\), with \(1/2<a<1\) and \(\delta=2a-1\), the probability
of at least \(m\) visits is asymptotic to \(C_a |F|^\delta m^{-\delta}\).
The minimum and the maximum of the site counts over any centered window
of radius \(o(m)\) both have tail \(C_a m^{-\delta}\) at level \(m\).
Counting the last \(m\) visits to zero expresses \(C_a\) through a
negative moment of a weighted Brownian local time. A discrete Tanaka formula
controls spatial oscillations on the scale of this tail probability.
\end{abstract}


\section{Introduction}

How many visits does the elephant random walk make to a finite set before
leaving it for good? The answer depends on the time of each return, since
the transition law retains the age of the walk even at the origin.
Bertoin \cite{Bertoin} studied the number of zeros in the diffusive regime
and Fang \cite{Fang} treated the critical case. In the superdiffusive regime,
Trinas \cite[Theorem~1.1 and Corollary~8.2]{Trinas} obtained sharp tails
for the time of the last visit, including estimates for growing targets.
For each site the total count is almost surely finite with infinite mean
\cite[Corollary~9.1]{Trinas}. The question of its distribution for finite
sets is raised in \cite[Section~10]{Trinas}. We determine the upper tail
and show how the size of the set enters the leading constant.

Fix \(1/2<a<1\) and write \(\delta=2a-1\). Let \(S_0=0\), let \(S_1\) be
a uniform random sign and put \(\F_n=\sigma(S_0,\ldots,S_n)\). We assume
\begin{equation}\label{transition}
 \Pp(S_{n+1}-S_n=\pm1\mid\F_n)
   =\tfrac12(1\pm aS_n/n),\qquad n\ge1 .
\end{equation}
This is the one-dimensional elephant random walk of Sch\"utz and Trimper
\cite{SchutzTrimper} with a symmetric first step. Indeed, a uniformly
chosen past step has conditional mean \(S_n/n\). Copying it with probability
\((1+a)/2\) and reversing it otherwise gives \eqref{transition}.
In particular the position is a time-inhomogeneous Markov chain.
Section~\ref{sec:pairs} shows why conditioning in \eqref{transition} on
the entire history matters.

For \(x\in\Z\) put \(\ell(x)=\sum_{n\ge1}\ind_{\{S_n=x\}}\).
Write \(f_a\) for the continuous density of \(Z=\lim_{n\to\infty}S_n/n^a\)
(see Lemma~\ref{marginals}). For a standard Brownian motion \(B\) define
\[
 q(t)=\int_1^t s^{-2a}\,ds=\frac{1-t^{-\delta}}{\delta},
 \qquad Y_t=t^a B_{q(t)},\qquad t\ge1.
\]
We use symmetric local time with \(\sgn(0)=0\), so that
\[
 L_T^0(Y)=|Y_T|-|Y_1|-\int_1^T\sgn(Y_t)\,dY_t,
 \qquad U_a=\lim_{T\to\infty}L_T^0(Y).
\]

\begin{theorem}\label{main}
Under \eqref{transition}, the constant
\[
 C_a=2f_a(0)\E[U_a^{\delta-1}]
\]
is finite and strictly positive. For every deterministic sequence of
nonnegative integers \(r_m=o(m)\), as \(m\to\infty\) through integers,
\begin{equation}\label{extrema}
 \Pp\Big(\min_{|x|\le r_m}\ell(x)\ge m\Big)
 \sim \Pp\Big(\max_{|x|\le r_m}\ell(x)\ge m\Big)
 \sim C_a m^{-\delta}.
\end{equation}
All extrema are over integer sites. For every fixed finite nonempty
\(F\subset\Z\), its occupation \(V_F=\sum_{x\in F}\ell(x)\) satisfies
\[
 \Pp(V_F\ge m)\sim C_a |F|^\delta m^{-\delta},
 \qquad
 \E[V_F^s]<\infty\ \Longleftrightarrow\ s<\delta
 \quad (s>0).
\]
\end{theorem}

Including time zero adds \(\ind_{\{0\in F\}}\) to \(V_F\) and leaves its
tail equivalent unchanged. In the last-visit theorem of
\cite{Trinas} the leading constant is the same for all fixed nonempty
finite targets. The factor \(|F|^\delta\) here comes from the near equality
of the site counts on paths with many visits.

The proof starts with a pathwise way to truncate the central count.
A visit contributes to the last \(m\) visits precisely when fewer than \(m\)
visits follow it. Starting from zero at a large even time \(k\), the number
of subsequent visits divided by \(\sqrt{k}\) converges in law to \(U_a\).
Summing over \(k\) on the scale \(m^2\) thus gives the asymptotics of
\(\E[\ell(0)\wedge m]\). To pass from the origin to a window we prove
that for each \(\eta>0\),
\begin{equation}\label{osc}
 \Pp\Big(\max_{|x|\le r_m}|\ell(x)-\ell(0)|>\eta m\Big)
     =o(m^{-\delta}).
\end{equation}
The key is to split time at \(r_m^2\). Before this time the outward drift
allows comparison with the two endpoints. Afterwards its contribution to
spatial differences is small in expectation.

\section{Point probabilities and late visits}

Write \(\Pp_{k,z}\) for the future law from \(S_k=z\), where \(k\ge1\),
\(|z|\le k\) and \(z\equiv k\pmod 2\). Iterating \eqref{transition} gives
this conditional law given \(\F_k\) on \(\{S_k=z\}\). The same statement
holds at finite stopping times by partitioning according to time and
position. Constants \(c,C>0\) may depend on \(a\) and change from line to
line. Subscripts indicate additional dependence.

We give the marginal estimates needed below, following the finite
differences and triangular interpolation of Trinas and Valle
\cite[Proposition~2.1 and Theorem~3.1]{TrinasValle}. Their uniform local
limit theorem applies with first-step parameter \(1/2\), so their
\(f_{1/2,a}\) is our \(f_a\).

\begin{lemma}\label{marginals}
The limit \(Z\) exists almost surely and has a bounded continuous density
with \(f_a(0)>0\). For \(p_n(x)=\Pp(S_n=x)\),
\begin{equation}\label{local}
 \sup_x p_n(x)\le C n^{-a},\qquad
 p_n(0)\sim 2 f_a(0)n^{-a}\quad(n\to\infty,\ n\ \text{even}).
\end{equation}
Almost surely \(|S_n|\to\infty\).
\end{lemma}

\begin{proof}
Put \(b_1=1\), \(b_{j+1}=b_j(1+a/j)\), \(\mu_j=aS_j/j\) and
\(\xi_{j+1}=S_{j+1}-S_j-\mu_j\). Summing
\(\log(1+a/j)-a\log(1+1/j)=O(j^{-2})\) gives \(b_j/j^a\to b\in(0,\infty)\).
The martingale \(M_j=S_j/b_j\) has increments \(\xi_{j+1}/b_{j+1}\).
Under any restart at or before \(n\),
\begin{equation}\label{var}
 \sum_{j\ge n}\E[(M_{j+1}-M_j)^2\mid\F_j]
 \le\sum_{j\ge n}b_{j+1}^{-2}\le C n^{-\delta}.
\end{equation}
Consequently \(M_n\) converges almost surely and in \(L^2\), giving the
asserted limit for \(S_n/n^a\).

Extend \(p_n\) by zero and put \(d_n(x)=p_n(x+2)-p_n(x)\).
With \(A_n(z)=(1+az/n)/2\) and \(D_n(z)=(1-az/n)/2\), the forward
equation and its difference at distance two are
\begin{align*}
 p_{n+1}(x)&=A_n(x-1)p_n(x-1)+D_n(x+1)p_n(x+1),\\
 d_{n+1}(x)&=A_n(x-1)d_n(x-1)+D_n(x+3)d_n(x+1).
\end{align*}
The second identity uses \(A_n(x+1)-D_n(x+1)=A_n(x-1)-D_n(x+3)\).
For the first line it suffices to consider \(|x|\le n+1\), and for the
second \(-n-3\le x\le n+1\). The coefficients are nonnegative on these
ranges once \(a(n+4)<n\). Their sums are \(1-a/n\) and \(1-2a/n\),
respectively. Iterating in the supremum norm gives
\(\|p_n\|_\infty\le Cn^{-a}\) and \(\|d_n\|_\infty\le Cn^{-2a}\).

Linearly interpolate the heights \(n^ap_n(x)/2\) at \(x/n^a\) for
\(x\equiv n\pmod 2\), including the zero heights outside the support.
The two bounds give uniform boundedness and a common Lipschitz constant.
These interpolants are densities of \((S_n+2V)/n^a\), where \(V\) is
independent with density \((1-|v|)_+\). Hence the associated measures
converge weakly to the law of \(Z\). By compactness on bounded intervals,
every subsequence has a locally uniformly convergent further subsequence.
Testing against continuous functions of compact support identifies every
such limit as the same continuous density \(f_a\). This gives local
uniform convergence and the limit of \(n^ap_n(0)/2\) along even times.

For positivity fix \(1<\beta<2a\). On the parity class of \(n\) we claim
\begin{equation}\label{lower}
 p_n(x)\ge c_n(1-x^2/n^\beta),\qquad
 c_{n+1}=c_n(1-a/n)(1-n^{-\beta})
\end{equation}
for \(n\ge n_0\) sufficiently large. At \(n_0\) take \(c_{n_0}>0\)
small, since \(n_0^{\beta/2}<n_0\) and all admissible sites have positive
mass. In the induction we only need \(|x|<(n+1)^{\beta/2}\).
After division by \(1-a/n\) the forward coefficients give a probability
distribution on \(x-1,x+1\) with second moment
\(1+(1-2a/(n-a))x^2\). Substituting \eqref{lower} in the forward equation
therefore gives the desired bound at \(n+1\) provided
\[
 1-\frac{2a}{n-a}\le(1-n^{-\beta})\left(\frac{n}{n+1}\right)^\beta .
\]
This holds eventually since the right side is \(1-\beta/n+o(n^{-1})\).
As \(\beta>1\), we have \(c_n\asymp n^{-a}\), proving \(f_a(0)>0\).
Finally \(\Pp(Z=0)=0\) implies escape.
\end{proof}

\begin{lemma}
For integers \(n\ge1\) and \(r\ge0\),
\begin{equation}\label{latebound}
 \Pp(\exists j\ge n:\ |S_j|\le r)\le C n^{-a}(r+\sqrt n).
\end{equation}
\end{lemma}

\begin{proof}
From \(S_n=z\) with \(|z|>r\), a hit forces
\(\sup_{j\ge n}|M_j-M_n|\ge (|z|-r)/b_n\), since \(b_j\) increases.
By Doob's inequality and \eqref{var} its conditional probability is at most
\(\min\{1,Cn/(|z|-r)^2\}\). Sum against \(p_n(z)\), using \eqref{local}
and the bound one inside the window. The sum of \(\min\{1,Cn/h^2\}\)
over positive integers \(h\) is \(O(\sqrt n)\).
\end{proof}

\section{Visit counts and a discrete Tanaka formula}

For \(1\le u\le v\) let \(L_{u,v}(x)=\sum_{j=u}^{v-1}\ind_{\{S_j=x\}}\).
We need one estimate uniform in the starting point and a sharper one for
the original walk.

\begin{lemma}\label{visits}
For any restart at or before \(u\), the expected value of \(L_{u,v}(x)\)
is at most \(C\sqrt v\), uniformly in \(x\). Under the original law,
\begin{equation}\label{mom}
 \E L_{u,v}(x)\le C v^{1-a},\qquad
 \E[L_{u,v}(x)^2]\le C v^{3/2-a}.
\end{equation}
\end{lemma}

\begin{proof}
After a visit to \(x\ge0\), the walk steps to \(x+1\) with probability
at least \(1/2\). Above \(x\) each right-step probability is at least
\(1/2\). Using the same independent uniforms to choose steps, the walk
from \(x+1\) stays at least as high as a simple symmetric walk from
\(x+1\) until the latter hits \(x\). For \(x<0\) apply this argument
to \(-S\). By reflection and Stirling's formula, a simple symmetric walk
from 1 avoids 0 for \(v\) steps with probability
\(2^{-v}\binom{v}{\lfloor v/2\rfloor}\ge c/\sqrt v\). Indeed, subtracting
the transition probabilities from \(-1\) from those from 1 and summing
over positive endpoints leaves the central binomial mass.

Thus at every visit before \(v\) the conditional probability of no further
visit before \(v\) is at least \(c/\sqrt v\). Successive conditioning at
visit times bounds the probability of at least \(h\) visits in \([u,v)\)
by \((1-c/\sqrt v)^{h-1}\) for \(h\ge1\). This proves the uniform bound.
Under the original law, summing \eqref{local} gives the first inequality
in \eqref{mom}. In the square of the count, condition at the earlier time
of each pair of distinct visits. The expected number of strictly later
visits is at most \(C\sqrt v\), so the second moment is at most
\((1+2C\sqrt v)\E L_{u,v}(x)\).
\end{proof}

Define
\begin{align*}
 R_{u,v}(x)&=|S_v-x|-|S_u-x|,\\
 G_{u,v}(x)&=\sum_{j=u}^{v-1}\sgn(S_j-x)\xi_{j+1},\qquad
 D_{u,v}(x)=\sum_{j=u}^{v-1}\sgn(S_j-x)\mu_j .
\end{align*}
The increment of \(|S_j-x|\) equals \(\sgn(S_j-x)(S_{j+1}-S_j)\)
away from \(x\) and equals one at \(x\). Consequently
\begin{equation}\label{tanaka}
 L_{u,v}(x)=R_{u,v}(x)-G_{u,v}(x)-D_{u,v}(x).
\end{equation}
In comparing two sites \(x,y\), the endpoint terms differ by at most
\(2|x-y|\). The difference of the signs has absolute value at most two
and vanishes outside the closed interval between the sites.

\section{Local time after a return to zero}

\begin{lemma}\label{restart}
As \(k\to\infty\) through even integers, under \(\Pp_{k,0}\),
\begin{equation}\label{restartlimit}
 \frac{N_k}{\sqrt k}\ \Rightarrow\ U_a,\qquad
 N_k=\sum_{j>k}\ind_{\{S_j=0\}} .
\end{equation}
Moreover \(0<U_a<\infty\) almost surely and
\(0<\E[U_a^{\delta-1}]<\infty\).
\end{lemma}

\begin{proof}
For even \(k\ge2\), \(p_k(0)>0\), so almost sure escape also holds
under \(\Pp_{k,0}\). Fix an integer \(T\ge2\).

\smallskip\noindent\emph{Path convergence.}
On \([1,T]\) set \(X_k(t)=S_{\lfloor kt\rfloor}/\sqrt k\). Since \(M_k=0\),
Doob's inequality and \eqref{var} give
\begin{equation}\label{maxpath}
 \E_{k,0}\max_{k\le j\le Tk}|S_j|^2
 \le C b_{Tk}^2 k^{-\delta}\le C_T k.
\end{equation}
Construct the steps using independent uniforms as in Lemma~\ref{visits}
and let \(e_{j+1}\) be the fair signs obtained from these uniforms with
threshold \(1/2\). The uncentered step differs from \(e_{j+1}\) with
conditional probability \(|\mu_j|/2\). Hence \(\xi_{j+1}-e_{j+1}\)
is a martingale difference in the uniform filtration with conditional
variance at most \(2|\mu_j|\). By \eqref{maxpath},
\[
 \E_{k,0}\max_{k\le l\le Tk}
 \left|\frac{1}{\sqrt k}\sum_{j=k}^{l-1}(\xi_{j+1}-e_{j+1})\right|^2
 \le \frac{8}{k}\sum_{j=k}^{Tk-1}\E_{k,0}|\mu_j|
 \le C_T k^{-1/2}.
\]
Donsker's theorem now gives convergence of
\(Z_k(t)=k^{-1/2}\sum_{j=k}^{\lfloor kt\rfloor-1}\xi_{j+1}\)
to Brownian motion \(W\) started at zero at time 1. The recursion yields
\[
 X_k(t)=Z_k(t)+\int_1^t aX_k(s)\,\frac{ds}{s}+\rho_k(t),
 \qquad \|\rho_k\|_\infty\le C_T k^{-1}\|X_k\|_\infty .
\]
Indeed \(1/j-\log(1+1/j)=O(j^{-2})\) on complete mesh intervals,
and the last partial interval has length at most \(1/k\).
Thus \(\|\rho_k\|_\infty\to0\) in probability. The solution map
\(z\mapsto x\) for \(x(t)=z(t)+\int_1^t ax(s)\,ds/s\) is Lipschitz
in the uniform norm by Gronwall's inequality. Skorokhod convergence
to a continuous path implies uniform convergence, so
\[
 X_k\ \Rightarrow\ \left(t^a\int_1^t s^{-a}\,dW_s\right)_{1\le t\le T}
 \ \stackrel{\mathrm{law}}{=}\ (Y_t)_{1\le t\le T}.
\]
The equality follows from the covariance of the Gaussian integrals.
In this realization \(dY_t=dW_t+(a/t)Y_t\,dt\) and
\(d\langle Y\rangle_t=dt\).

\smallskip\noindent\emph{From paths to visits.}
Write \(H_x=L_{k,Tk}(x)\). For \(0<\varepsilon<1\) and
\(|x|\le\varepsilon\sqrt k\), orthogonality and Lemma~\ref{visits} give
\[
 \E_{k,0}|G_{k,Tk}(x)-G_{k,Tk}(0)|^2
 \le4\sum_{|z|\le\varepsilon\sqrt k}\E_{k,0}H_z
 \le C_T(\varepsilon\sqrt k+1)\sqrt k .
\]
On the support of the sign difference,
\(|\mu_j|\le a\varepsilon/\sqrt k\), so the drift terms differ by at
most \(2aT\varepsilon\sqrt k\). By \eqref{tanaka},
\begin{equation}\label{averageerror}
 \sup_{|x|\le\varepsilon\sqrt k}
 \E_{k,0}\frac{|H_x-H_0|}{\sqrt k}
 \le C_T\big(\varepsilon+\sqrt{\varepsilon+k^{-1/2}}\big).
\end{equation}
The average of \(H_x/\sqrt k\) over these sites is exactly
\[
 \frac{\sqrt k}{2\lfloor\varepsilon\sqrt k\rfloor+1}
 \int_1^T\ind_{\{|X_k(t)|\le\varepsilon\}}\,dt
 \ \Rightarrow\
 \frac1{2\varepsilon}\int_1^T\ind_{\{|Y_t|\le\varepsilon\}}\,dt .
\]
The last functional is continuous at continuous paths spending zero
Lebesgue time at \(\pm\varepsilon\). This holds almost surely by Fubini's
theorem and the Gaussian densities for \(t>1\).

As \(\varepsilon\downarrow0\) the right side converges in probability
to \(L_T^0(Y)\). Indeed, for
\(h_\varepsilon(y)=(2\varepsilon)^{-1}
\int_{-\varepsilon}^{\varepsilon}|y-z|\,dz\),
the derivative is \(y/\varepsilon\) clipped to \([-1,1]\), and the
second derivative is \(\varepsilon^{-1}\ind_{\{|y|<\varepsilon\}}\)
almost everywhere. It\^o's formula, by smooth approximation, identifies
the right side with
\[
 h_\varepsilon(Y_T)-h_\varepsilon(Y_1)
       -\int_1^T h_\varepsilon'(Y_t)\,dY_t .
\]
Now \(h_\varepsilon\to|\cdot|\) uniformly and
\(h_\varepsilon'\to\sgn\) boundedly. The It\^o isometry for the Brownian
part and dominated convergence for the drift give the asserted limit.
Testing against bounded Lipschitz functions and using \eqref{averageerror},
first as \(k\to\infty\) and then as \(\varepsilon\downarrow0\), gives
\begin{equation}\label{finite}
 L_{k,Tk}(0)/\sqrt k\ \Rightarrow\ L_T^0(Y).
\end{equation}

\smallskip\noindent\emph{Infinite horizon.}
For \(h>0\), a zero at or after \(Tk\) implies either
\(|M_{Tk}|\le h\sqrt k/b_k\) or
\(\sup_{j\ge Tk}|M_j-M_{Tk}|\ge h\sqrt k/b_k\).
By \eqref{var} and Doob's inequality the second probability is at most
\(C h^{-2}T^{-\delta}\). For fixed \(T\) the path limit gives
\(b_k M_{Tk}/\sqrt k\Rightarrow T^{-a}Y_T=B_{q(T)}\).
Its limiting density is bounded uniformly in \(T\ge2\), since
\(q(T)\ge q(2)>0\). Thus
\[
 \limsup_{\substack{k\to\infty\\ k\ \mathrm{even}}}
 \Pp_{k,0}(\exists j\ge Tk:\ S_j=0)
 \le Ch+Ch^{-2}T^{-\delta}.
\]
Let \(T\to\infty\) and then \(h\downarrow0\). Off this event,
\(N_k=L_{k,Tk}(0)-1\), where the subtraction removes the initial visit.

Since \(B_{1/\delta}\ne0\) almost surely, \(Y\) has no zeros after some
finite random time. Its local time then stays constant, so \(U_a<\infty\).
Applying the product rule to \(t^a|B_{q(t)}|\) and comparing the two
Tanaka formulas gives
\[
 L_T^0(Y)=\int_1^T t^a\,dL_{q(t)}^0(B)\ge L_{q(T)}^0(B).
\]
The terms from differentiating \(t^a\) cancel because the multiplier
preserves the sign. Thus \(U_a\ge L_{1/\delta}^0(B)\), which has the law
of \(|B_{1/\delta}|\) by L\'evy's identity. In particular \(U_a>0\)
almost surely and its moment of order \(\delta-1\in(-1,0)\) is finite.
Finally \(L_T^0(Y)\uparrow U_a\), so \eqref{finite} and the preceding
late-visit bound imply \eqref{restartlimit} by bounded Lipschitz testing.
\end{proof}

\section{Counting the last visits}

\begin{proposition}\label{central}
As \(m\to\infty\),
\(\Pp(\ell(0)\ge m)\sim 2f_a(0)\E[U_a^{\delta-1}]m^{-\delta}\).
\end{proposition}

\begin{proof}
Put \(H(m)=\E[\ell(0)\wedge m]\). On each path with finitely many
zeros, exactly \(\ell(0)\wedge m\) of the positive-time zeros have
strictly fewer than \(m\) later zeros. Summing their indicators and
conditioning at time \(k\) gives
\begin{equation}\label{last}
 H(m)=\sum_{\substack{k\ge2\\ k\ \mathrm{even}}}
 p_k(0)\,\Pp_{k,0}(N_k<m).
\end{equation}
Set \(\gamma=2-2a=1-\delta\). Fix \(0<\varepsilon<1<A\).
The terms with \(k<\varepsilon m^2\) sum to at most
\(C\varepsilon^{1-a}m^\gamma\) by \eqref{local}.
Those with \(k>Am^2\) count at most \(m\) visits on paths with a zero
after \(Am^2\) and none on other paths. Thus by \eqref{latebound} their
sum is at most \(C A^{-\delta/2}m^\gamma\).

For the remaining terms we have
\begin{align}
 &\lim_{m\to\infty}m^{-\gamma}
 \sum_{\substack{\varepsilon m^2\le k\le A m^2\\ k\ \mathrm{even}}}
 p_k(0)\,\Pp_{k,0}(N_k<m) \notag\\
 &\hspace{35mm}= f_a(0)\int_\varepsilon^A
             t^{-a}\Pp(U_a<t^{-1/2})\,dt .\label{integral}
\end{align}
Indeed, on each interval \([k/m^2,(k+2)/m^2)\) put the height
\((m^{2a}/2)p_k(0)\Pp_{k,0}(N_k<m)\). Its integral over the interval
equals the scaled summand. The mesh \(2/m^2\) thus cancels the span
factor two in \eqref{local}. For each interior \(t\), the corresponding
index satisfies \(k/m^2\to t\), so \(m/\sqrt k\to t^{-1/2}\).
By \eqref{local} and Lemma~\ref{restart}, the heights converge to the
integrand including \(f_a(0)\) except possibly at the countably many
\(t\) for which \(t^{-1/2}\) is an atom of \(U_a\). The heights are
bounded by \(C\varepsilon^{-a}\) and the discrepancies at the endpoints
have length \(O(m^{-2})\). Dominated convergence proves \eqref{integral}.

Removing the cutoffs and using Tonelli's theorem yields
\[
 \lim_{m\to\infty}\frac{H(m)}{m^\gamma}
 = f_a(0)\E\int_0^{U_a^{-2}} t^{-a}\,dt
 =\frac{f_a(0)}{1-a}\E[U_a^{\delta-1}]=:K\in(0,\infty).
\]
Since \(H(m)=\sum_{j=1}^m\Pp(\ell(0)\ge j)\), monotonicity gives,
for \(\lambda>1\), \(l=\lfloor m/\lambda\rfloor\) and
\(u=\lfloor\lambda m\rfloor\) with \(u>m\),
\[
 \frac{H(u)-H(m)}{u-m}
 \le\Pp(\ell(0)\ge m)\le
 \frac{H(m)-H(l)}{m-l}.
\]
After multiplication by \(m^\delta\) the bounds converge respectively to
\(K(\lambda^\gamma-1)/(\lambda-1)\) and
\(K(1-\lambda^{-\gamma})/(1-\lambda^{-1})\).
Letting \(\lambda\downarrow1\) gives the common limit
\(\gamma K=2f_a(0)\E[U_a^{\delta-1}]\).
\end{proof}

\section{Spatial oscillations}

We now work under the original law. The second moment in \eqref{mom}
retains the factor \(v^{1-a}\) from the marginal probabilities. This
will give the required power of \(m\) when \(v\) is of order \(m^2\).

\begin{lemma}\label{chain}
For integers \(1\le u\le v\) and \(r\ge1\), put
\[
 Q_{u,v}(r)=\max_{|x|,|y|\le r}|G_{u,v}(x)-G_{u,v}(y)|.
\]
Then \(\E[Q_{u,v}(r)^4]\le C r^2 v^{3/2-a}\).
\end{lemma}

\begin{proof}
For \(x<y\), the martingale \(J_i=G_{u,i}(x)-G_{u,i}(y)\),
\(u\le i\le v\), starts at zero. Since \(|\xi_{j+1}|\le2\), its
quadratic variation satisfies
\[
 V=\sum_{j=u}^{v-1}(J_{j+1}-J_j)^2\le16\sum_{z=x}^y L_{u,v}(z).
\]
To see that \(\E J_v^4\le C\E V^2\), square the identity
\(J_v^2=2\sum_{j=u}^{v-1}J_j(J_{j+1}-J_j)+V\). Orthogonality followed
by Cauchy--Schwarz and Doob's \(L^4\) inequality gives
\begin{align*}
 \E J_v^4
 &\le8\E\big[(\max_i |J_i|)^2 V\big]+2\E V^2\\
 &\le C(\E J_v^4)^{1/2}(\E V^2)^{1/2}+2\E V^2 .
\end{align*}
Absorb half of the left side. Cauchy--Schwarz in the sum over sites
and \eqref{mom}, with \(y-x+1\le2(y-x)\), now give
\begin{equation}\label{increments}
 \E|G_{u,v}(x)-G_{u,v}(y)|^4\le C(y-x)^2v^{3/2-a}.
\end{equation}

Take the least power \(D=2^b\ge2r\). At level \(i\), \(0\le i\le b\),
divide \([-r,-r+D]\) into \(2^i\) equal intervals. Let \(W_i\) be the
largest absolute increment of \(G_{u,v}\) across one such interval.
Bounding the fourth power of the maximum by the sum of fourth powers
in \eqref{increments} gives
\[
 \|W_i\|_4\le C D^{1/2}2^{-i/4}v^{(3/2-a)/4}.
\]
Approximate any integer site in this enlarged interval from the left on
each successive grid. The initial approximation differs from the left
endpoint by at most one level-zero interval. Each refinement moves at
most one interval of the finer grid, and the final grid has unit mesh.
Thus \(Q_{u,v}(r)\le2\sum_{i=0}^b W_i\). Minkowski's inequality and
\(D<4r\) give the result.
\end{proof}

\begin{proposition}\label{spatial}
For every deterministic \(r_m=o(m)\) as in Theorem~\ref{main} and every
\(\eta>0\), the estimate \eqref{osc} holds.
\end{proposition}

\begin{proof}
The oscillation vanishes for \(r_m=0\). On indices with \(r=r_m\ge1\),
fix \(A>1\) and take \(s=r^2\), \(v=\lceil Am^2\rceil\).
Eventually \(1\le s<v\). By \eqref{latebound},
\begin{equation}\label{cut}
 \limsup_{m\to\infty}m^\delta
 \Pp(\exists j\ge v:\ |S_j|\le r)\le C A^{-\delta/2}.
\end{equation}
On the complementary event we only need the counts on \([1,s)\)
and \([s,v)\).

For \(0\le x\le r\), the difference
\(\sgn(S_j-x)-\sgn(S_j-r)\) is nonnegative and vanishes outside
\([x,r]\), where \(\mu_j\ge0\). Hence \(D_{1,s}(x)\ge D_{1,s}(r)\).
For \(-r\le x\le0\), the difference
\(\sgn(S_j-x)-\sgn(S_j+r)\) is nonpositive and supported on
\([-r,x]\), where \(\mu_j\le0\). Thus \(D_{1,s}(x)\ge D_{1,s}(-r)\).
The drift enters \eqref{tanaka} with a minus sign, so these one-sided
comparisons and nonnegativity give
\begin{align*}
 \max_{|x|\le r}|L_{1,s}(x)-L_{1,s}(0)|
 &\le \max_{|x|\le r} L_{1,s}(x)\\
 &\le L_{1,s}(r)+L_{1,s}(-r)+2r+Q_{1,s}(r).
\end{align*}
This includes the empty interval when \(s=1\). By \eqref{mom} the
expected sum of the two endpoint counts is at most
\(Cs^{1-a}=Cr^{1-\delta}\).

On \([s,v)\) all differences \(|D_{s,v}(x)-D_{s,v}(0)|\) for
\(|x|\le r\) are bounded by
\[
 D^*=2a\sum_{j=s}^{v-1}\frac{|S_j|}{j}\ind_{\{|S_j|\le r\}} .
\]
By \eqref{local} and \(\sum_{|z|\le r}|z|=r(r+1)\),
\[
 \E D^*\le Cr^2\sum_{j=s}^\infty j^{-1-a}
 \le Cr^2s^{-a}=Cr^{1-\delta}.
\]
Thus \eqref{tanaka} bounds the maximum difference from the central
count on this interval by \(2r+Q_{s,v}(r)+D^*\).

Adding the bounds, the deterministic contribution \(4r\) is at most
\(\eta m/3\) for large \(m\). Markov's inequality gives
\[
 m^\delta\Pp\big(L_{1,s}(r)+L_{1,s}(-r)+D^*>\eta m/3\big)
 \le C_\eta(r/m)^{1-\delta}\longrightarrow0 .
\]
For the remaining terms Lemma~\ref{chain} gives
\begin{align*}
 m^\delta\Pp\big(Q_{1,s}(r)+Q_{s,v}(r)>\eta m/3\big)
 &\le C_\eta m^{\delta-4}r^2v^{3/2-a}\\
 &\le C_{\eta,A}(r/m)^2\longrightarrow0 ,
\end{align*}
since \(2(3/2-a)=2-\delta\). The only remaining contribution to the
scaled upper limit is bounded by \eqref{cut}. Letting \(A\to\infty\)
proves \eqref{osc}.
\end{proof}

\section{Window extrema and finite sets}

\begin{proof}[Proof of Theorem~\ref{main}]
Let \(E_m\) denote the event in \eqref{osc} for \(0<\eta<1\).
Off \(E_m\) all counts in the window are within \(\eta m\) of
\(\ell(0)\). Hence
\begin{align*}
 \Pp\big(\ell(0)\ge(1+\eta)m\big)-\Pp(E_m)
 &\le \Pp\Big(\min_{|x|\le r_m}\ell(x)\ge m\Big)\\
 &\le \Pp\Big(\max_{|x|\le r_m}\ell(x)\ge m\Big)\\
 &\le \Pp\big(\ell(0)\ge(1-\eta)m\big)+\Pp(E_m).
\end{align*}
Real thresholds are rounded up. After multiplication by \(m^\delta\),
Propositions~\ref{central} and~\ref{spatial} give the outer limits
\(C_a(1+\eta)^{-\delta}\) and \(C_a(1-\eta)^{-\delta}\).
Letting \(\eta\downarrow0\) proves \eqref{extrema}.

For a fixed nonempty finite \(F\), take \(R=\max_{x\in F}|x|\),
\(d=|F|\) and \(h=\lceil m/d\rceil\). Since \(d(h-1)<m\le dh\),
\[
 \Big\{\min_{|x|\le R}\ell(x)\ge h\Big\}
 \subseteq\{V_F\ge m\}
 \subseteq\Big\{\max_{|x|\le R}\ell(x)\ge h\Big\}.
\]
Both outer probabilities are asymptotic to \(C_a h^{-\delta}\sim
C_a d^\delta m^{-\delta}\). Finally, for \(s>0\),
\[
 \E[V_F^s]=\sum_{m\ge1}\big(m^s-(m-1)^s\big)\Pp(V_F\ge m).
\]
The summands are asymptotic to \(sC_a d^\delta m^{s-1-\delta}\).
This gives convergence exactly for \(s<\delta\), with harmonic
divergence at equality.
\end{proof}

\section{Conditioning on the current position}
\label{sec:pairs}

The restart in \eqref{last} uses the conditional law of the whole future.
We exhibit a nearest-neighbor process with the same consecutive-pair laws
and the same limiting density for which the central occupation has a
different tail exponent.

\begin{proposition}
There is a process \(\widetilde S\) such that
\((\widetilde S_n,\widetilde S_{n+1})\) has the law of \((S_n,S_{n+1})\)
for every \(n\ge0\), and \(\widetilde S_n/n^a\) converges almost surely to
a variable with density \(f_a\), yet
\[
 \Pp\big(\widetilde\ell(0)\ge m\big)
 \sim 2^{1-a} f_a(0)m^{-a},\qquad
 \widetilde\ell(0)=\sum_{n\ge1}\ind_{\{\widetilde S_n=0\}} .
\]
\end{proposition}

\begin{proof}
Let \(F_n\) be the distribution function of \(S_n\). For all times use
the same uniform variable \(V\) on \((0,1)\) and put
\[
 \widetilde S_n=\min\{x\in\Z:F_n(x)\ge V\}.
\]
This gives the required marginals. Since the original walk has unit
steps, \(F_n(x-1)\le F_{n+1}(x)\le F_n(x+1)\). For
\(z=\widetilde S_n\) we obtain
\[
 F_{n+1}(z-2)\le F_n(z-1)<V\le F_n(z)\le F_{n+1}(z+1).
\]
Thus \(|\widetilde S_{n+1}-z|\le1\), and parity forces equality.
For either process, the probability of a step from \(z\) to \(z+1\)
for \(z\equiv n\pmod 2\) equals
\(F_n(z)-F_{n+1}(z-1)\). Indeed, an endpoint at or below \(z-1\)
must have come from at or below \(z\), and the only step from this
lower set to above \(z-1\) starts at \(z\). This determines the pair
laws, hence also the conditional transition probabilities given the
current position.

Let \(F_Z\) be the continuous distribution function of \(Z\), and put
\(Q(u)=\inf\{y:F_Z(y)\ge u\}\). Except at the countably many values
taken on nontrivial constant intervals of \(F_Z\), each \(u\in(0,1)\)
satisfies
\[
 F_Z(Q(u)-h)<u<F_Z(Q(u)+h)\qquad(h>0).
\]
By weak convergence these strict inequalities hold for the distribution
functions of \(S_n/n^a\) for all sufficiently large \(n\) at each fixed
\(h\). Taking \(u=V\) and \(h=1/j\), \(j\ge1\), gives almost sure
convergence of \(\widetilde S_n/n^a\) to \(Q(V)\), which has law \(F_Z\).

By symmetry the event \(\{\widetilde S_{2j}=0\}\) corresponds, up to
null endpoints, to an interval for \(V\) centered at \(1/2\) of length
\(p_{2j}(0)\). These intervals are nested when ordered by length.
Intersecting the first \(m\) intervals gives a lower bound, and taking
the union from index \(m\) onwards gives an upper bound. Thus
\[
 \min_{1\le j\le m}p_{2j}(0)
 \le \Pp\big(\widetilde\ell(0)\ge m\big)
 \le \sup_{j\ge m}p_{2j}(0).
\]
By \eqref{local}, \(p_{2j}(0)\sim 2^{1-a}f_a(0)j^{-a}\).
Beyond any sufficiently large fixed index the relative error is
arbitrarily small, and all earlier masses are strictly positive.
Both bounds therefore have the claimed equivalent.
\end{proof}

Since \(a>\delta\), the two tail exponents differ even though all
conditional step probabilities given the present position agree.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}